\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Sharp Density Bounds for Quadratic Boolean Edge Rules in Square-Free Hypercubes},pdfauthor={Liuning Peng}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\edgeDensity}{\operatorname{edgeDensity}}

\title{Sharp Density Bounds for Quadratic Boolean Edge Rules in Square-Free Hypercubes}
\author{Liuning Peng\\
\small ORCID: \href{https://orcid.org/0009-0004-2819-1782}{0009-0004-2819-1782}}
\date{December 14, 2026}

\begin{document}

\maketitle

\begin{abstract}
Let $H$ be a subgraph of the $n$-dimensional hypercube with no four-cycle.
Suppose that, in each coordinate direction, the indicator of a retained edge is a Boolean polynomial of degree at most two over $\F_2$.
Writing $p_i$ for the density in direction $i$, we prove
\[
  \sum_{i=0}^{n-1}\max(2p_i-1,0)^2\le 1,
  \qquad
  \edgeDensity(H)\le \frac12+\frac{1}{2\sqrt n}\quad(n\ge1).
\]
The density estimate improves the logarithmic error term in Blair's bound for quadratic rules. Both inequalities attain equality in every dimension $n=4^r$, $r\ge0$. This gives the optimal constant in the uniform inverse-square-root bound. We do not determine the exact extremum in every dimension.

The proof applies the minimum weight of quadratic Boolean polynomials on an affine subspace to show that the edge signs of any two directions of density greater than one half have nonpositive mean product. A cubic example on the five-dimensional cube shows where this argument fails. The main statements have been checked in Lean~4.
\end{abstract}

\section{Introduction}

Erd\H{o}s Problem \#86~\cite{Erdos86} asks for the maximum number of edges $\operatorname{ex}(Q_n, C_4)$ in a $C_4$-free subgraph $H$ of the $n$-dimensional hypercube $Q_n$ on vertex set $\{0,1\}^n \cong \F_2^n$. Erd\H{o}s conjectured that the extremal edge density approaches $1/2$:
\[
  \lim_{n \to \infty} \frac{\operatorname{ex}(Q_n, C_4)}{n 2^{n-1}} = \frac{1}{2}.
\]
Zhou et al.~\cite{ZhouEtAl2026} proved an asymptotic upper bound of $0.59088405$ for the unrestricted problem. Our results concern the additional hypothesis that each directional indicator has degree at most two over $\F_2$.

The same numerical bound as in Theorem~\ref{thm:sharp} occurs in an earlier problem. Bialostocki~\cite{Bialostocki} proved that if both color classes of a two-coloring of the edges of $Q_n$ are $C_4$-free, each class contains at most $(n+\sqrt n)2^{n-2}$ edges. Brass, Harborth, and Nienborg~\cite{BHN1995} attained this count when $n=4^r$. For further context on colorings with one or three edges of each color on every square, see Wang~\cite{Wang}. The upper bound here requires no restriction on the complementary color class. A quadratic rule may leave entire squares empty. For example, retaining all edges of just one direction in $Q_3$ produces a matching and leaves a square in its complement.

Blair~\cite{Blair2026} showed that for quadratic rules the density is at most $1/2+O((\log n)^{-1/10})$. We obtain a finite-dimensional bound by controlling the positive directional biases. To establish sharpness we give a recursive realization of the known lower-bound count and verify that its directional rules are quadratic. The example in Proposition~\ref{prop:cubic} shows that the pairwise inequality used in the proof need not extend to degree three. The unrestricted problem remains open.

\subsection{Notation and Main Results}

Identify the vertex set of $Q_n$ with $V_n = \F_2^n$. For a subgraph $H \subseteq Q_n$ and each direction $i \in \{0, \dots, n-1\}$, set
\begin{align*}
  f_i(x) &:= \mathbf{1}[\{x, x \oplus e_i\} \in E(H)] \in \{0,1\}, &
  p_i &:= \E_x[f_i(x)] = 2^{-n} \sum_{x \in \F_2^n} f_i(x), \\
  s_i(x) &:= 2 f_i(x) - 1 \in \{-1, +1\}, &
  \E[s_i s_j] &:= 2^{-n} \sum_{x \in \F_2^n} s_i(x) s_j(x),
\end{align*}
where $x$ is uniform on $\F_2^n$. For $n\ge1$ we put $\edgeDensity(H) := \frac{1}{n} \sum_{i=0}^{n-1} p_i$. Each retained edge is counted at both endpoints in its direction, so this quantity is $|E(H)|/(n2^{n-1})$. We call $H$ a \emph{quadratic hypercube subgraph} (\texttt{IsQuadGraph}) if every $f_i$ agrees with a polynomial $q_i : \F_2^n \to \F_2$ of total degree at most $2$, and a \emph{cubic hypercube subgraph} (\texttt{IsCubicGraph}) if every $f_i$ has total degree at most $3$.

\begin{theorem}[Exact Pairwise Non-Positive Correlation and Weighted Bias Bound]
\label{thm:weighted}
Let $H \subseteq Q_n$ be a $C_4$-free quadratic subgraph. Then:
\begin{enumerate}
  \item[(a)] For every pair of distinct directions $i \ne j$ satisfying $p_i > 1/2$ and $p_j > 1/2$, we have $\E[s_i s_j] \le 0$.
  \item[(b)] The positive directional biases satisfy
  \[
    \sum_{i=0}^{n-1} \max(2p_i - 1, 0)^2 \le 1.
  \]
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Sharp Upper Bound for All $n \ge 1$]
\label{thm:sharp}
For every integer $n \ge 1$ and every $C_4$-free quadratic subgraph $H \subseteq Q_n$,
\[
  \edgeDensity(H) \le \frac{1}{2} + \frac{1}{2\sqrt{n}}.
\]
\end{theorem}

\begin{theorem}[Matching Infinite Recursive Equality Family on $Q_{4^r}$]
\label{thm:bhn}
For every integer $r \ge 0$, there exists an explicit quadratic subgraph $H_r = \mathrm{bhnQuadGraph}(r) \subseteq Q_{4^r}$ such that:
\begin{enumerate}
  \item[(i)] $H_r$ is a quadratic hypercube subgraph (\texttt{IsQuadGraph});
  \item[(ii)] both $H_r$ and its hypercube complement $Q_{4^r} \setminus H_r$ are $C_4$-free (a bichromatic $C_4$-free two-coloring of $E(Q_{4^r})$);
  \item[(iii)] every coordinate direction has density $p_k = \frac{1}{2} + \frac{1}{2\sqrt{4^r}} = \frac{1}{2} + 2^{-(r+1)}$, achieving simultaneous equality
  \[
    \edgeDensity(H_r) = \frac{1}{2} + \frac{1}{2\sqrt{4^r}}
    \qquad\text{and}\qquad
    \sum_{k=0}^{4^r - 1} \max(2p_k - 1, 0)^2 = 1.
  \]
\end{enumerate}
\end{theorem}

\begin{remark}
Because $H_r$ and its hypercube complement $Q_{4^r} \setminus H_r$ have distinct edge densities $\frac{1}{2} + \frac{1}{2\sqrt{4^r}}$ and $\frac{1}{2} - \frac{1}{2\sqrt{4^r}}$, the two color classes are not isomorphic; Theorem~\ref{thm:bhn}(ii) establishes bichromatic $C_4$-freeness.
\end{remark}

\begin{proposition}[A cubic obstruction in dimension five]
\label{prop:cubic}
There exists an explicit $C_4$-free subgraph $H_{\mathrm{cub}} = \mathrm{q5CubicGraph} \subseteq Q_5$ such that:
\begin{enumerate}
  \item[(i)] $H_{\mathrm{cub}}$ is cubic (\texttt{IsCubicGraph}) and strictly non-quadratic ($\neg\texttt{IsQuadGraph}$);
  \item[(ii)] $p_0 = p_1 = 5/8 > 1/2$ (and $p_2 = p_3 = p_4 = 0$);
  \item[(iii)] $\E[s_0 s_1] = +1/8 > 0$.
\end{enumerate}
\end{proposition}

\section{Polarization and minimum weight on affine subspaces}

Every quadratic polynomial $q : \F_2^n \to \F_2$ has the form
\[
  q(x) = c + \sum_{a=0}^{n-1} L_a x_a + \sum_{0 \le a < b < n} U_{a,b} x_a x_b \pmod 2.
\]
Define its symmetric alternating matrix $B^{\mathrm{sym}}_{a,b} := U_{\min(a,b), \max(a,b)}$ for $a \ne b$ and $B^{\mathrm{sym}}_{a,a} := 0$, and the linear map $(B_q h)_a := \sum_b B^{\mathrm{sym}}_{a,b} h_b$. Polarization gives, for all $x, h \in \F_2^n$,
\begin{equation}
\label{eq:polar}
  q(x + h) = q(x) + q(h) + c + \langle B_q h, x \rangle.
\end{equation}
In particular, the discrete directional derivative $D_h q(x) := q(x + h) + q(x)$ is an affine function of $x$.

\begin{lemma}[$RM(2, d)$ Minimum Weight on Affine Subspaces]
\label{lem:rm2}
Let $q : \F_2^n \to \F_2$ be quadratic, let $W \subseteq \F_2^n$ be an additive subgroup, and let $x_0 \in \F_2^n$. If there exists $w_0 \in W$ with $q(x_0 + w_0) = 1$, then
\[
  |W| \le 4 \cdot |\{w \in W : q(x_0 + w) = 1\}|.
\]
\end{lemma}

\begin{proof}
We proceed by strong induction on $|W|$. If $|W| = 1$, then $w_0 \in W$ gives at least one point where $q(x_0 + w) = 1$, so $|W| = 1 \le 4 \cdot 1$.

Now assume $|W| \ge 2$ and pick any nonzero $a \in W$. Choose a coordinate $k$ with $a_k = 1$, and set $H := \{w \in W : w_k = 0\}$. Then $H$ is an additive subgroup of $W$ with $W = H \sqcup (a + H)$, $|W| = 2|H|$, and $|H| < |W|$. By~\eqref{eq:polar}, for every $w \in H$,
\[
  q(x_0 + w + a) = q(x_0 + w) + \ell(w),
  \qquad
  \ell(w) := q(a) + c + \langle B_q a, x_0 \rangle + \langle B_q a, w \rangle.
\]
Let $H_1 := \{w \in H : \ell(w) = 1\}$.

\textbf{Case 1: $H_1 = \emptyset$ ($\ell|_H \equiv 0$).}
Then $q(x_0 + w + a) = q(x_0 + w)$ for all $w \in H$. Hence $q(x_0 + \cdot)$ does not vanish identically on $H$, and its weight on $W$ is twice its weight on $H$. By the induction hypothesis on $H$,
\[
  |W| = 2|H| \le 8|\{w \in H : q(x_0 + w) = 1\}| = 4|\{w \in W : q(x_0 + w) = 1\}|.
\]

\textbf{Case 2: $H_1 \ne \emptyset$.}
If $\langle B_q a, u \rangle = 0$ for all $u \in H$, then $\ell$ is constant equal to $1$ on $H$, so $H_1 = H$ and $|H| \le 2|H_1|$. Otherwise there exists $u \in H$ with $\langle B_q a, u \rangle = 1$; translation by $u$ bijects $H \setminus H_1$ onto $H_1$, giving $|H| = 2|H_1|$. In both subcases, $|H| \le 2|H_1|$. Moreover, for every $w \in H_1$ we have $q(x_0 + w + a) = q(x_0 + w) + 1$, so exactly one of $w$ and $w + a$ satisfies $q(x_0 + \cdot) = 1$. Summing over $w \in H_1$ gives
\[
  |\{w \in W : q(x_0 + w) = 1\}|
  \ge |\{w \in H_1 : q(x_0 + w) = 1\}| + |\{w \in H_1 : q(x_0 + w + a) = 1\}|
  = |H_1|.
\]
Therefore $|W| = 2|H| \le 4|H_1| \le 4|\{w \in W : q(x_0 + w) = 1\}|$.
\end{proof}

\section{Proof of Theorems~\ref{thm:weighted} and~\ref{thm:sharp}}

Let $H \subseteq Q_n$ be a $C_4$-free quadratic subgraph with axis polynomials $q_0, \dots, q_{n-1}$. Undirectedness gives $q_i(x + e_i) = q_i(x)$ for all $x \in \F_2^n$. Write $\chi(z) := (-1)^z = 1 - 2z \in \{-1, +1\}$, so $s_i(x) = -\chi(q_i(x))$ and $s_i(x) s_j(x) = \chi(q_i(x)) \chi(q_j(x))$.

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
Fix $i\ne j$ with $p_i > 1/2$ and $p_j > 1/2$, so $\sum_x \chi(q_i(x)) < 0$ and $\sum_x \chi(q_j(x)) < 0$. Using $q_i(x + e_i) = q_i(x)$ and $q_j(x + e_j) = q_j(x)$ to shift each of the four terms in the product over $x \in \F_2^n$ yields
\[
  4 \sum_{x \in \F_2^n} s_i(x) s_j(x)
  = \sum_{x \in \F_2^n} \bigl(\chi(q_i(x)) + \chi(q_i(x + e_j))\bigr)\bigl(\chi(q_j(x)) + \chi(q_j(x + e_i))\bigr).
\]
Let
\[
  S := \{x \in \F_2^n : q_i(x + e_j) = q_i(x) \text{ and } q_j(x + e_i) = q_j(x)\}.
\]
Outside $S$, at least one factor vanishes. On $S$, $C_4$-freeness forbids $(q_i(x), q_j(x)) = (1, 1)$, so checking the remaining three pairs $(0,0), (1,0), (0,1)$ gives
\[
  \bigl(2\chi(q_i(x))\bigr)\bigl(2\chi(q_j(x))\bigr)
  = 4\bigl(\chi(q_i(x)) + \chi(q_j(x)) - 1\bigr)
  = 4\bigl(1 - 2\mathbf{1}[q_i(x)=1] - 2\mathbf{1}[q_j(x)=1]\bigr).
\]
Dividing by $4$, we obtain the exact identity
\begin{equation}
\label{eq:corr-id}
  2^n \E[s_i s_j] = |S| - 2|\{x \in S : q_i(x) = 1\}| - 2|\{x \in S : q_j(x) = 1\}|.
\end{equation}

If $S = \emptyset$, then $\E[s_i s_j] = 0 \le 0$. Assume now that $S \ne \emptyset$ and pick $x_0 \in S$. By~\eqref{eq:polar}, $S = x_0 + W$ where
\[
  W := \{w \in \F_2^n : \langle B_{q_i} e_j, w \rangle = 0 \text{ and } \langle B_{q_j} e_i, w \rangle = 0\}
\]
is an additive subgroup of $\F_2^n$. We claim that $q_i$ does not vanish identically on $S$. Partition $\F_2^n = A_i \sqcup B_i$, where $A_i := \{x : q_i(x + e_j) = q_i(x)\}$ and $B_i := \{x : q_i(x + e_j) \ne q_i(x)\}$. On $B_i$, the involution $x \mapsto x + e_j$ preserves $B_i$ and flips the sign of $\chi(q_i(x))$, so $\sum_{x \in B_i} \chi(q_i(x)) = 0$. Consequently,
\[
  \sum_{x \in A_i} \chi(q_i(x)) = \sum_{x \in \F_2^n} \chi(q_i(x)) < 0,
\]
which implies $|A_i| < 2|\{x \in A_i : q_i(x) = 1\}|$. On the other hand, $A_i = x_0 + U_i$ where $U_i = \{w : \langle B_{q_i} e_j, w \rangle = 0\}$, and $W = \{w \in U_i : \langle B_{q_j} e_i, w \rangle = 0\}$ has index at most $2$ in $U_i$, so $|A_i| = |U_i| \le 2|W| = 2|S|$. If $q_i$ vanished identically on $S \subseteq A_i$, then $\{x \in A_i : q_i(x) = 1\}$ and $S$ would be disjoint subsets of $A_i$, yielding
\[
  2|\{x \in A_i : q_i(x) = 1\}| \le 2(|A_i| - |S|) \le |A_i|,
\]
a contradiction.

By symmetry, neither $q_i$ nor $q_j$ vanishes identically on $S = x_0 + W$. Applying Lemma~\ref{lem:rm2} to both $q_i$ and $q_j$ on $x_0 + W$ gives $4|\{x \in S : q_i(x) = 1\}| \ge |S|$ and $4|\{x \in S : q_j(x) = 1\}| \ge |S|$. Substituting into~\eqref{eq:corr-id} yields
\[
  2 \cdot 2^n \E[s_i s_j] = 2|S| - 4|\{x \in S : q_i(x) = 1\}| - 4|\{x \in S : q_j(x) = 1\}| \le 0,
\]
establishing part~(a).

For part~(b), set $w_i := \max(2p_i - 1, 0) \ge 0$, $A := \sum_{i=0}^{n-1} w_i^2$, and $X(x) := \sum_{i=0}^{n-1} w_i s_i(x)$. Since $w_i \E[s_i] = w_i(2p_i - 1) = w_i^2$ for every $i$, we have $\E[X] = A$. For every $i \ne j$, either $w_i w_j = 0$ or $p_i, p_j > 1/2$, so part~(a) implies $w_i w_j \E[s_i s_j] \le 0$. Expanding the nonnegative variance gives
\[
  0 \le \E\bigl[(X - A)^2\bigr]
  = \sum_{i=0}^{n-1} w_i^2 \E[s_i^2] + \sum_{i \ne j} w_i w_j \E[s_i s_j] - A^2
  \le A - A^2,
\]
whence $A \le 1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sharp}]
By Theorem~\ref{thm:weighted}(b) and the Cauchy--Schwarz inequality,
\[
  \sum_{i=0}^{n-1} (2p_i - 1)
  \le \sum_{i=0}^{n-1} \max(2p_i - 1, 0)
  \le \sqrt{n \sum_{i=0}^{n-1} \max(2p_i - 1, 0)^2}
  \le \sqrt{n}.
\]
For $n \ge 1$, dividing by $2n$ and adding $1/2$ yields
\[
  \edgeDensity(H) = \frac{1}{2} + \frac{1}{2n}\sum_{i=0}^{n-1} (2p_i - 1) \le \frac{1}{2} + \frac{1}{2\sqrt{n}}. \qedhere
\]
\end{proof}

\section{Proof of Theorem~\ref{thm:bhn}: An infinite family attaining equality}

For $b \in \{0, 1, 2, 3\}$, define four base quadratic polynomials $F_b : \F_2^4 \to \F_2$:
\begin{align*}
  F_0(S) &= S_1 + S_2 + S_3 + S_1 S_2 + S_1 S_3 + S_2 S_3, \\
  F_1(S) &= 1 + S_3 + S_0 S_2 + S_0 S_3 + S_2 S_3, \\
  F_2(S) &= 1 + S_1 + S_0 S_1 + S_0 S_3 + S_1 S_3, \\
  F_3(S) &= 1 + S_2 + S_0 S_1 + S_0 S_2 + S_1 S_2.
\end{align*}
Direct finite inspection (certified by \texttt{decide} in Lean) verifies three properties:
\begin{enumerate}
  \item $F_b(S + e_b) = F_b(S)$ for all $b \in \{0,1,2,3\}$ and $S \in \F_2^4$;
  \item for all $b_1 \ne b_2 \in \{0,1,2,3\}$ and all $S \in \F_2^4$ (six unordered direction pairs and sixteen choices of the base vertex),
  \begin{equation}
  \label{eq:bhn-base}
    \neg\bigl(F_{b_1}(S) = F_{b_1}(S + e_{b_2}) \;\wedge\; F_{b_2}(S) = F_{b_2}(S + e_{b_1})\bigr);
  \end{equation}
  \item $\sum_{S \in \F_2^4} \chi(F_b(S)) = -8$ for every $b \in \{0,1,2,3\}$.
\end{enumerate}

Identify $\operatorname{Fin}(4^{r+1}) \simeq \operatorname{Fin}(4) \times \operatorname{Fin}(4^r)$ via $k = b \cdot 4^r + i$, write $x \in \F_2^{4^{r+1}}$ as four blocks $(x^{(0)}, x^{(1)}, x^{(2)}, x^{(3)}) \in (\F_2^{4^r})^4$, and define the block parities $S_c(x) := \sum_{p=0}^{4^r - 1} x^{(c)}_p \in \F_2$. Define $q^{(r)}_k : \F_2^{4^r} \to \F_2$ recursively by $q^{(0)}_0(x) \equiv 1$ and
\begin{equation}
\label{eq:bhn-rec}
  q^{(r+1)}_{(b, i)}(x) := 1 + F_b\bigl(S_0(x), S_1(x), S_2(x), S_3(x)\bigr) + q^{(r)}_i\bigl(x^{(b)}\bigr).
\end{equation}
Let $H_r = \mathrm{bhnQuadGraph}(r) \subseteq Q_{4^r}$ have edge $\{x, x \oplus e_k\}$ if and only if $q^{(r)}_k(x) = 1$.

\begin{proof}[Proof of Theorem~\ref{thm:bhn}]
\textbf{(i) Quadraticity and symmetry.}
Since each $S_c(x)$ is linear in $x$, every product $S_c(x) S_d(x)$ ($c < d$) is quadratic in $x$. Inductively, \eqref{eq:bhn-rec} defines an explicit quadratic polynomial $q^{(r)}_k$ of degree at most $2$, and axis invariance $q^{(r)}_k(x + e_k) = q^{(r)}_k(x)$ follows by induction from $F_b(S + e_b) = F_b(S)$.

\textbf{(ii) Bichromatic $C_4$-freeness.}
Every $4$-cycle in a subgraph of $Q_n$ is an axis-aligned $2$-dimensional square $\{x, x \oplus e_u, x \oplus e_u \oplus e_v, x \oplus e_v\}$ with $u \ne v$. We prove by induction on $r$ that for every $u \ne v$, $x \in \F_2^{4^r}$, and color $c \in \F_2$, it is impossible that all four values $q^{(r)}_u(x)$, $q^{(r)}_u(x + e_v)$, $q^{(r)}_v(x)$, $q^{(r)}_v(x + e_u)$ equal $c$. For $r = 0$ this is vacuous since $4^0 = 1$. For $r + 1$, write $u = (b_1, i_1)$ and $v = (b_2, i_2)$:
\begin{itemize}
  \item If $b_1 = b_2 = b$, then $i_1 \ne i_2$. Flipping $u$ or $v$ only flips $S_b(x)$, leaving $F_b(S(x))$ unchanged across all four edges of the square. Subtracting $1 + F_b(S(x))$ yields a monochromatic square of color $c + 1 + F_b(S(x))$ in $Q_{4^r}$, contradicting the induction hypothesis.
  \item If $b_1 \ne b_2$, then flipping $v$ leaves $x^{(b_1)}$ unchanged and flips $S_{b_2}$, while flipping $u$ leaves $x^{(b_2)}$ unchanged and flips $S_{b_1}$. Equality of opposite edges therefore implies $F_{b_1}(S) = F_{b_1}(S + e_{b_2})$ and $F_{b_2}(S) = F_{b_2}(S + e_{b_1})$, contradicting~\eqref{eq:bhn-base}.
\end{itemize}
Taking $c = 1$ proves that $H_r$ is $C_4$-free; taking $c = 0$ proves that its hypercube complement $Q_{4^r} \setminus H_r$ is $C_4$-free.

\textbf{(iii) Exact character sums and densities.}
We prove by induction on $r$ that for every direction $k$,
\[
  2^r \sum_{x \in \F_2^{4^r}} \chi(q^{(r)}_k(x)) = -2^{4^r}.
\] For $r = 0$, $2^0 \cdot (-2) = -2^1$. For $r + 1$ and $k = (b, i)$, since $F_b(S)$ does not depend on $S_b$, swapping $x^{(b)}$ with an independent dummy block $u \in \F_2^{4^r}$ factors the sum:
\[
  2^{4^r} \sum_{x \in \F_2^{4^{r+1}}} \chi(q^{(r+1)}_k(x))
  = -\left(\sum_{y \in (\F_2^{4^r})^4} \chi\bigl(F_b(S(y))\bigr)\right)
     \left(\sum_{u \in \F_2^{4^r}} \chi\bigl(q^{(r)}_i(u)\bigr)\right).
\]
Because $4^r \ge 1$, the map $y \mapsto S(y)$ partitions $(\F_2^{4^r})^4$ into $16$ fibers of equal size $2^{4^{r+1}} / 16$, so $2 \sum_y \chi(F_b(S(y))) = -2^{4^{r+1}}$. Multiplying by $2^{r+1}$ and applying the induction hypothesis yields
\[
  2^{4^r} \cdot 2^{r+1} \sum_{x \in \F_2^{4^{r+1}}} \chi(q^{(r+1)}_k(x))
  = -\bigl(-2^{4^{r+1}}\bigr)\bigl(-2^{4^r}\bigr)
  = -2^{4^r} \cdot 2^{4^{r+1}},
\]
and canceling $2^{4^r}$ completes the induction. Hence every axis satisfies $2p_k - 1 = 2^{-r} = 1 / \sqrt{4^r}$, giving $\edgeDensity(H_r) = \frac{1}{2} + \frac{1}{2\sqrt{4^r}}$ and $\sum_{k=0}^{4^r - 1} \max(2p_k - 1, 0)^2 = 4^r \cdot (2^{-r})^2 = 1$.
\end{proof}

\section{A cubic obstruction in dimension five}

To clarify why the pairwise non-positive correlation mechanism of Theorem~\ref{thm:weighted}(a) does not extend directly to $\F_2$-degree $3$, we analyze the explicit subgraph $H_{\mathrm{cub}} = \mathrm{q5CubicGraph} \subseteq Q_5$ defined via the fiber index $z = x_2 + 2x_3 + 4x_4 \in \{0, 1, \dots, 7\}$, with $f_2 = f_3 = f_4 \equiv 0$ and $(f_0, f_1)$ specified in Table~\ref{tab:q5}.

\begin{table}[ht]
\centering
\begin{tabular}{cccc}
\toprule
Fiber index $z$ & $(f_0(x), f_1(x))$ & Fiber densities $(p_0, p_1)$ & $\E[s_0 s_1 \mid z]$ \\
\midrule
$z = 0$ & $(0, 0)$ & $(0, 0)$ & $+1$ \\
$z \in \{1, 2, 3\}$ & $(1, x_0)$ & $(1, 1/2)$ & $0$ \\
$z \in \{4, 5, 6\}$ & $(x_1, 1)$ & $(1/2, 1)$ & $0$ \\
$z = 7$ & $(x_1, x_0)$ & $(1/2, 1/2)$ & $0$ \\
\bottomrule
\end{tabular}
\caption{Fiberwise definition of the $C_4$-free cubic obstruction $H_{\mathrm{cub}} \subseteq Q_5$.}
\label{tab:q5}
\end{table}

\begin{proof}[Proof of Proposition~\ref{prop:cubic}]
\textbf{(i) $C_4$-freeness and exact algebraic degree $3$.}
Since $f_2 = f_3 = f_4 \equiv 0$, any $C_4$ must be a $\{0, 1\}$-square inside a single fiber $z$. On $z = 0$ there are no edges; on $z \in \{1, 2, 3\}$, $f_1(x) = x_0$ takes opposite values on parallel direction-$1$ edges; on $z \in \{4, 5, 6\}$, $f_0(x) = x_1$ takes opposite values on parallel direction-$0$ edges; and on $z = 7$, both opposite pairs alternate. Thus $H_{\mathrm{cub}}$ is $C_4$-free.

By $\F_2$ M\"{o}bius inversion, the exact algebraic normal forms of $f_0$ and $f_1$ are
\begin{align*}
  f_0(x) &= x_2 + x_3 + x_1 x_4 + x_2 x_3 + x_2 x_4 + x_3 x_4 + x_2 x_3 x_4, \\
  f_1(x) &= x_4 + x_0 x_2 + x_0 x_3 + x_2 x_3 x_4 + x_0 x_2 x_3 + x_0 x_2 x_4 + x_0 x_3 x_4,
\end{align*}
while $f_2 = f_3 = f_4 = 0$. Hence $H_{\mathrm{cub}}$ is cubic (\texttt{IsCubicGraph}). Furthermore, every quadratic polynomial $q$ satisfies $D_{h_1} D_{h_2} D_{h_3} q \equiv 0$ identically, whereas $D_{e_2} D_{e_3} D_{e_4} f_0(0) = 1 \ne 0$, certifying $\neg\texttt{IsQuadGraph}(H_{\mathrm{cub}})$.

\textbf{(ii)--(iii) High densities and positive correlation.}
Averaging Table~\ref{tab:q5} uniformly over the $8$ fibers gives
\[
  p_0 = \frac{0 + 3 \cdot 1 + 3 \cdot \frac{1}{2} + \frac{1}{2}}{8} = \frac{5}{8},
  \qquad
  p_1 = \frac{0 + 3 \cdot \frac{1}{2} + 3 \cdot 1 + \frac{1}{2}}{8} = \frac{5}{8},
  \qquad
  \E[s_0 s_1] = \frac{1}{8} > 0. \qedhere
\]
\end{proof}

Structurally, the failure of Theorem~\ref{thm:weighted}(a) at degree $3$ arises because $\{D_{e_1} f_0 = 0\} = \{z \le 3\}$ has $f_0$-density $3/4 > 1/2$, yet the common derivative locus $W = \{D_{e_1} f_0 = 0\} \cap \{D_{e_0} f_1 = 0\} = \{z = 0\}$ is only a $1/4$-fraction of $\{D_{e_1} f_0 = 0\}$ (rather than index at most $2$ as in the affine case). Consequently, both $f_0$ and $f_1$ can vanish identically on $W$ while maintaining $p_0 = p_1 = 5/8 > 1/2$, making the right-hand side of~\eqref{eq:corr-id} strictly positive. This rules out extending part (a) unchanged. It does not disprove the density bound for higher degrees.

\section{Formal verification and reproducibility}

The file \texttt{SharpQuadraticBound.lean} imports only Mathlib. The main statements appear in the namespace \texttt{Erdos86SharpQuad}.
\begin{center}
\begin{tabular}{ll}
\toprule
Statement & Lean declaration \\
\midrule
Lemma~\ref{lem:rm2} & \texttt{rm2\_min\_weight\_subgrp} \\
Theorem~\ref{thm:weighted}(a) & \texttt{quad\_pair\_nonpos\_corr} \\
Theorem~\ref{thm:weighted}(b) & \texttt{quad\_weighted\_bias\_sq\_sum\_le\_one} \\
Theorem~\ref{thm:sharp} & \texttt{quad\_sharp\_edgeDensity\_le} \\
Theorem~\ref{thm:bhn} & \texttt{bhnQuadGraph\_edgeDensity} and related lemmas \\
Proposition~\ref{prop:cubic} & \texttt{q5CubicGraph\_pairCorr\_01} and related lemmas \\
\bottomrule
\end{tabular}
\end{center}
The combined statement also checks both color classes in the equality construction and the degree and correlation claims for the cubic example. In the upper bound, the dimension, the absence of a four-cycle and the degree restriction specify the domain. No conjectural structural hypothesis is assumed.

The \href{https://gist.github.com/Magicalliuning/cc02be5724b10086e3223bc87fa4ef23/03a23f55b55dbd1358fc505838175ecc038bc3d1}{archived Lean source and initial manuscript} are available under the project account Magicalliuning. This version clarifies the scope of sharpness and the comparison with earlier coloring results. The Lean source is unchanged. To inspect the statement and its dependencies, append the following commands to a copy of the source and check it with Lean~4.33.1 and matching Mathlib.
\begin{verbatim}
#check @Erdos86SharpQuad.sharp_quadratic_paper1_bundle
#print axioms Erdos86SharpQuad.sharp_quadratic_paper1_bundle
\end{verbatim}
The only axioms reported are \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.

\paragraph{Disclosure.}
The author selected the research direction and coordinated the project. AI systems in Antigravity generated the mathematical arguments, the Lean formalization and most of the text. OpenAI Codex assisted with the literature search, verification and editing. The formal check concerns the Lean statements. No independent human verification of the full argument or peer review is claimed. This work is distributed under CC BY 4.0.


\begin{thebibliography}{9}
\raggedright

\bibitem{Bialostocki}
A.~Bialostocki,
\emph{Some Ramsey type results regarding the graph of the $n$-cube},
Ars Combinatoria \textbf{16-A} (1983), 39--48.

\bibitem{Blair2026}
D.~Blair,
\emph{Erd\H{o}s \#86: affine, quadratic and Fourier construction barriers}. See Theorem~7 and the quantitative estimate in the formalization,
\href{https://github.com/derekblair/math-proofs/pull/293}{\texttt{derekblair/math-proofs}, PR \#293}, December 2026.

\bibitem{BHN1995}
P.~Brass, H.~Harborth, and H.~Nienborg,
\emph{On the maximum number of edges in a $C_4$-free subgraph of $Q_n$},
Journal of Graph Theory \textbf{19}(1) (1995), 17--23.
DOI: \texttt{10.1002/jgt.3190190104}.

\bibitem{Wang}
L.~Wang,
\emph{The frustration index of fully frustrated hypercubes},
\href{https://arxiv.org/abs/2611.14906}{arXiv:2611.14906} (2026).

\bibitem{ZhouEtAl2026}
Z.~Zhou, H.~Ma, R.~Yang, T.~Ren, K.~Yang, and S.~Li,
\emph{The Extremal Number $\mathrm{ex}(Q_7,C_4)$ and Further Bounds for $C_4$-Free Hypercube Subgraphs},
preprint \href{https://arxiv.org/abs/2611.27284v2}{arXiv:2611.27284v2}, November 2026.

\bibitem{Erdos86}
P.~Erd\H{o}s,
\emph{Problems and results in combinatorial analysis and combinatorial number theory},
in Graph Theory, Combinatorics, and Applications, Vol.~1 (Kalamazoo, MI, 1988) (1991), 397--406.

\end{thebibliography}
\end{document}